\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=31mm,top=29mm,bottom=32mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,float}
\usepackage[hidelinks]{hyperref}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb N}}
\DeclareUnicodeCharacter{1D9C}{\ensuremath{{}^{\mathsf c}}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\land}}
\hypersetup{pdftitle={Range-relaxed graceful labellings of trees with labels below 7m/5},
  pdfauthor={Mohammad Toosi},pdfkeywords={graceful labelling, trees, range-relaxed graceful labelling, formal verification}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\one}{\mathbf 1}
\newcommand{\PP}{\mathcal P}
\newcommand{\KK}{\mathcal K}
\newcommand{\CC}{\mathcal C}
\newcommand{\EE}{\mathcal E}
\newcommand{\UU}{\mathcal U}
\newcommand{\RR}{\mathrm R}
\newcommand{\FF}{\mathrm F}
\newcommand{\GG}{\mathrm G}
\newcommand{\VV}{\mathrm V}
\newcommand{\JJ}{\mathrm J}
\newcommand{\OO}{\mathrm O}
\newcommand{\tY}{\mathsf Y}
\newcommand{\tM}{\mathsf M}
\newcommand{\tXY}{\mathsf{XY}}
\newcommand{\tXX}{\mathsf{XX}}
\newcommand{\Ds}{D_*}
\newcommand{\lean}[1]{\texttt{#1}}
\title{Range-relaxed graceful labellings of trees\\ with labels below $7m/5$}
\author{Mohammad Toosi}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext[1]{For the author's statement on the preparation of this paper, see page~\pageref{statement}.}
\endgroup
\vspace{-2em}
\begin{abstract}
Let $T$ be a tree with $m\ge3$ edges whose bipartition classes have
sizes $a\le b$. We show that the vertices of $T$ can be labelled with
distinct nonnegative integers so that all edge differences are distinct
and the largest label is at most $m+\min\{a-1,\lfloor 2m/5\rfloor-1\}$.
In particular, every such tree has a range-relaxed graceful labelling
with all labels below $7m/5$. This answers a question of Van Bussel from
2002, who asked for a bound of roughly this size. The proof uses two
constructions. The first is a greedy queue, and the second builds the
labelling recursively along the tree. The first works well if the tree
has many vertices of a certain kind, the second if it has few, and
together they give the bound. The recursion needs a classification of
the local structure at a vertex, which involves a large finite
computation. The theorem, including this computation, has been formally
verified in Lean~4.
\end{abstract}

\normalsize

\section{Introduction}

Let $T$ be a tree with $m$ edges. A labelling of $T$ is an injection
$f$ from $V(T)$ into the nonnegative integers, and the \emph{length} of
an edge $xy$ is $|f(x)-f(y)|$. The labelling is \emph{graceful} if it
takes values in $[0,m]$ and all edge lengths are distinct. The
Graceful Tree Conjecture, usually attributed to Rosa, asserts that
every tree has a graceful labelling; see Gallian's
survey~\cite{Gallian} for its history.

A labelling with all $m$ edge lengths distinct but with labels in a
larger interval $[0,M]$ is called a \emph{range-relaxed graceful
labelling}, and the question is how small $M$ can be taken for every
tree. Van Bussel~\cite[Theorem~1]{VB} proved that $M=2m-\diam(T)$ is
always possible, and asked~\cite[\S5.1]{VB} whether
$M=(2-\varepsilon)m$ suffices for some fixed $\varepsilon>0$, and in
particular whether one can take $M$ to be roughly $7m/5$. The first of
these questions was raised again by Barrientos and
Krop~\cite[Question~1]{BK} and by Okechukwu~\cite{O}. Barrientos and Krop
also obtained $M=m+\ex(T)$ for a certain excess $\ex(T)$, and Sethuraman,
Ragukumar and Slater~\cite{SRS} gave another improvement of Van Bussel's
bound.

Stronger bounds are known for large trees. Adamaszek, Allen, Grosu and
Hladk\'y~\cite{AAGH} obtained $M=(1+\varepsilon)m$ for sufficiently large
trees of maximum degree at most $\eta m/\log m$. Peng and Wu~\cite{PW}
state $M=m+O(m\log\log m/\log m)$ for all sufficiently large $m$, and
Younso~\cite{Y} states $M=m+o(m)$. For every $m$, the
author~\cite{T1} proved $M={m+150000\,(m+1)^{5/6}\sqrt{\log(2m+2)}}$.
These bounds are below $2m$ only for very large trees. For all
$m$, the author first proved $M=m+a-1\le\lfloor(3m-1)/2\rfloor$
in~\cite{T2}, where $a$ is the size of the smaller bipartition class, and
then $M=\lfloor(207m-134)/142\rfloor<1.458\,m$ in~\cite{T3}. The closely
related gracesize problem is studied in~\cite{LPW,RS}.

Our result is the following.

\begin{theorem}\label{main}
Let $T$ be a tree with $m\ge3$ edges and bipartition classes of sizes
$a\le b$. There is an injective labelling of $T$ by nonnegative
integers with pairwise distinct absolute edge differences and largest
label at most
\[
  m+\min\bigl\{a-1,\ \lfloor 2m/5\rfloor-1\bigr\}.
\]
Trees with fewer than three edges have graceful labellings.
\end{theorem}

\begin{corollary}\label{cor}
Every tree with $m\ge3$ edges has a range-relaxed graceful labelling
with all labels in $\{0,1,\ldots,\lfloor7m/5\rfloor-1\}$.
\end{corollary}

This gives a positive answer to the second question above. Van Bussel also
asked for an analogous bound for vertex-relaxed graceful labellings, which
we do not consider here.

\paragraph{Idea of the proof.}
As in~\cite{T2,T3} we place the two bipartition classes separately so
that all edge \emph{sums} are distinct. This gives a labelling with largest
label at most $m+F$, where $F$ is called the surplus, and we want to make
$F$ small. We bound $F$ in two ways. Both bounds involve the number $\mu$
of \emph{marked} vertices, which are those with certain small
configurations two or three levels below them.

Section~\ref{sec:queue} gives a queue construction with $2F\le m+1-\mu$,
which is good if there are many marked vertices.
Sections~\ref{sec:profiles}--\ref{sec:induction} give a second
construction with essentially $6F\le 2(m+1)+2\mu-14$, which is good if
there are few. If we add twice the first inequality to the second, then
$\mu$ cancels and the theorem follows.

\paragraph{What is proved here and what is verified by computer.}
The second construction is recursive and has a general part and a local
part. The general part is proved in full below. It consists of the join of
two labelled rooted trees, the prices that control the cost of many joins,
and the induction. The local part describes what can be done at one vertex
with the branches of height at most two below it. It is stated as
Theorem~\ref{local} and Propositions~\ref{units}, \ref{placements}
and~\ref{terminal}. Its proof is a long case analysis with a large finite
computation, and we do not write it out. The same applies to one small
fact about paths in Section~\ref{sec:accounting}. Section~\ref{sec:lean}
describes the method.

The complete proof of all these statements, and of Theorem~\ref{main}, is
contained in a formalization in Lean~4 with Mathlib which accompanies this
paper. So the reader does not have to trust any unverified computation.
Some of the steps that we prove below are proved in a different way in the
formalization.

\section{Reduction to distinct sums}\label{sec:reduction}

We first pass from edge differences to edge sums, which are easier to work
with. Give each vertex of $T$ an integer position, such that the positions
on each side of the bipartition are distinct and the sums of positions
across the edges are distinct. Suppose that the positions on the two sides
lie in $[0,A)$ and $[0,B)$ respectively. Keep the first positions and
replace each second position $y$ by $A+B-1-y$. All new labels on the second side
are at least $A$, so all labels are distinct, and the edge differences
are $A+B-1$ minus the sums. The labels are at most
$A+B-1=m+F$, where
\[
                         F=A+B-(m+1)
\]
is the \emph{surplus}. We write $n=m+1$ for the number of vertices.
From now on $F$ denotes the least surplus obtainable in this way. All
intervals below consist of integers.

\section{A queue and marked vertices}\label{sec:queue}

In this section we describe the first construction. It gives a small
surplus if many vertices are marked in the following sense.

Root $T$ at a leaf. The height of a vertex is its maximum distance to
a descendant. We \emph{mark} a vertex in either of the following cases:
\begin{enumerate}
\item it has a grandchild which is a leaf, or a grandchild whose only
child is a leaf;
\item it has height three, exactly one nonleaf child, and at most one
leaf child.
\end{enumerate}
Let $\mu$ be the number of marked vertices.

\begin{lemma}\label{queue}
Let $m\ge1$. Then $2F\le n-\mu$ and $F\le a-1$.
\end{lemma}
\begin{proof}
Link each vertex marked by the first rule to one grandchild as in that
rule, and each other marked vertex to any of its grandchildren. In the
second case the grandchild has height one, since the vertex has height
three and no grandchild which is a leaf. The links form a matching:
their upper ends have height at least two, their lower ends have
height at most one, and each vertex has at most one grandparent. The
two ends of a link lie on the same side. We show that if $p$
links have their ends on a side $A$ of the tree, then
\begin{equation}\label{oneside}
   F\le |A|-p,\qquad\text{and}\qquad F\le|A|-1\ \text{ when no link is used.}
\end{equation}
Averaging the first bound over the two sides gives $2F\le n-\mu$, and
the second bound on the smaller side gives $F\le a-1$.

The idea for~\eqref{oneside} is as follows. We go through the vertices of
$A$ in a suitable order and place their children one after another, always
at the next position on the other side. If a sum is already taken, we skip
a position or insert a gap. We charge each of these losses, with at most one
exception, to a different block of vertices of $A$, and then count the
blocks.

\paragraph{Blocks and moves.}
Let $B$ be the other side. Joining each vertex of $A$ except the
highest one to its grandparent makes $A$ into a tree. Contract the $p$
links in this tree. The resulting vertices are called \emph{blocks}.
A block is a single vertex or a linked pair, and it will receive one
position, or two consecutive positions $x,x+1$, on side $A$. In a pair
from the first rule the upper vertex gets $x$, and in a pair from the
second rule the lower vertex gets $x$. The vertex of a block
nearest to the root is its \emph{attachment}. The blocks are
\emph{reserved} one after another in increasing order of position,
starting at zero, and we allow later insertions of gaps between blocks.

Each vertex of $B$ other than the root of $T$ is a \emph{move} in the
block of its parent. In a pair, the move which is the child of the
upper vertex and the parent of the lower one is the \emph{connector}.
All other moves are \emph{single}, and in a block which is a single vertex
they count as left single moves. In either kind of pair, at most one
single move is at the right position $x+1$, and it is a leaf. Indeed in
the first rule the right vertex has at most one child, which is
a leaf, and in the second rule the right vertex has only the connector
and at most one leaf as children. The ordinary order of moves in a
block is: the left single moves, the connector, the right single move.

Positions on side $B$ are used in increasing order, with some skipped.
A single move at position $x$ using the current position $y$ proposes
the sum $x+y$. A connector of the pair at $x,x+1$ proposes $x+y$ and
$x+y+1$. When a move is placed, we reserve new blocks for all blocks
attached at its children outside the current block, and we record the
\emph{incoming sum} $x'+y$ of each, where $x'$ is the position of its
attachment. Every block except the first is reserved exactly once.
Attachment positions increase strictly and the positions $y$ do not
decrease, so incoming sums increase strictly with the order of blocks.
New incoming sums exceed all earlier sums and all proposals of the
current move.

\paragraph{The start.}
Reserve the first block. If the root of $T$ is in $A$, it is the first
block by itself or the upper vertex of it, and no incoming sum is
recorded for this block. If the root is in $B$ and the attachment of
the first block is on the left, give the root position zero, record the
incoming sum zero, and use $B$ positions from one on. If the root
is in $B$ and the attachment is on the right, treat the root as a
second right single move of the first block. In this last case the left
single moves are leaves, so that no incoming sum is recorded before the
connector is placed, and the two right single moves are leaves of $T$.

\paragraph{Ordinary steps.}
A value is \emph{occupied} if it is the sum of a placed move or a recorded
incoming sum, and \emph{free} otherwise.
A block is active while it has an unplaced move. Take the first active
block and its first unplaced move. We maintain that the sums of placed
moves, and the incoming sums which have been charged, are below the
least proposal $s$. If $s$ equals an incoming sum, skip
$y$ and charge the skip to this incoming sum. If all
proposals are free, place the move. Both steps preserve the condition.

It remains to treat a connector with $s$ free and $s+1$ equal to
an incoming sum. That sum belongs to a later block, since the incoming
sum of the current block has an earlier $y$ and is at most $s$. Insert
a gap immediately before this later block, shifting its
positions and those of all later blocks by one. Charge the gap to
the incoming sum, which is now $s+2$, and place the connector. Only
incoming sums move, and those that move are now at least $s+2$, in
their old order. No later block has contributed the sum of a placed
move at this time. Indeed, moves are placed in advance below only in the first
active block after the one whose right leaf is waiting, and that block is
the current one afterwards.
Sums charged earlier are below the shifted ones, so no incoming sum is
charged twice.

This case does not arise in a first block with its attachment on the
right, as no incoming sum precedes its connector. So if the pair has an
unplaced right single move now, there is only one. If it has none, the next
proposal is at least $s+3$ and the condition holds again.

Otherwise one leaf is still to be placed at the position $r=x+1$. Let $y$ be the next $B$ position, and put $z=r+y=s+2$. This
value is occupied, and above $z$ only uncharged incoming sums
are occupied. We show how to place this leaf and return to ordinary
steps, with a single additional skip if the process ends here.

\paragraph{One occupied value.}
While $z+1$ is occupied, skip $y$, charge the skip to the incoming sum
$z+1$, and increase $y$ and $z$ by one. This ends with $z+1$ free. If no
later block is active, use one additional skip and place the leaf at
$y+1$. This ends the process.

Otherwise let the first later active block start at $r+d$. Suppose
$d\ge2$. Try its next move at $y$. If a proposal is occupied,
skip $y$ and charge the skip, and otherwise place the move. In both
cases place the waiting leaf at $y+1$, with sum $z+1$. The sums just
tested are at least $z+2$. The next proposal in that block or beyond is
at least $z+d+2$, which is above all of them, because a tested connector
starts at $r+d$ and a tested single move is at $r+d+1$ at most.

Suppose $d=1$. If the later block has an unplaced left single move,
place it at $y$, with sum $z+1$, and repeat the present procedure with
$y+1$. If it has no left single move but a right single move, try this
right single move at $y$, even if its connector is not yet placed. It
proposes $z+2$. Place it if this is free and otherwise skip and charge.
Then place the waiting leaf at $y+1$ and return to ordinary steps.
The remaining case is a block at $r+1,r+2$ with only its connector
left. If $z+2$ is occupied, skip $y$, charge the skip, and place the
leaf at $y+1$. If $z+2$ is free, place the connector at $y$, with sums
$z+1,z+2$, and continue as follows.

\paragraph{Two occupied values.}
Increase $y$ and $z$ by one. Now $z$ and $z+1$ are occupied, above them
only uncharged incoming sums are occupied, and all later active blocks
start at $r+3$ or later. While $z+2$ is occupied, skip and charge, and
increase $y$ and $z$. If there is no later active block, then we
proceed differently from the start: instead of placing the bare
connector in advance, use one additional skip, place the
waiting leaf, and process that connector ordinarily. The leaf reserves
nothing, and in this case the connector reserves no active block, so the
process ends. This case can be recognized before the advance.

Otherwise use $y$ and $y+1$ for moves in advance or for charged skips,
and then place the leaf at $y+2$, with sum $z+2$. At each of the
two positions consider the first later active block. Its proposals are
at least $z+3$, so $z+2$ stays free. At $y$ use the rule of ordinary
steps with one change. If the move is a connector with lower
proposal $L$ free, $L+1$ occupied, and its right single move unplaced,
then skip $y$, charge the skip to $L+1$, and at $y+1$ try that right
single move, with sum $L+2$. If its right single move is absent,
the ordinary shift finishes the block and leaves the charged
sum $L+2$ below the next proposal, which is at least $L+3$.
No move has passed this connector, so the shift is allowed.

At $y+1$ try the right single move just mentioned in the special case,
and otherwise the next move in ordinary order. Its proposals exceed all
sums placed or charged at $y$. Place it if all its proposals are free, and
otherwise skip and charge. If no active block is left after
$y$, use one additional skip at $y+1$, and the process ends with the
leaf. The next ordinary proposal, at $y+3$ or later, is above all sums
placed or charged in the two advance steps.

\paragraph{Counting.}
Each step places a move, uses up an uncharged incoming sum, or is the
one additional skip at the end. So the process terminates. The gaps
on side $A$ and the skips on side $B$ are the only unused positions, so
$F$ is at most their number. There are $|A|-p$ blocks, and the first has
no incoming sum that can be charged. Hence there are at most
$|A|-p-1$ charges and one additional skip. The additional skip
occurs only if there is a connector. This proves~\eqref{oneside}.
\end{proof}

\section{Profiles and joins}\label{sec:profiles}

We now begin with the second construction, which builds placements of rooted
trees by joining smaller ones. When two trees are joined, the placement of
each of them has to avoid some edge sums which are needed elsewhere. So we
have to know how much room a tree needs when a given number of sums is
forbidden. The following definitions describe this.

For a rooted tree we count the side of the root first. Let $q\ge0$ be
an integer and $Z$ a finite set of nonnegative integers, whose members
are called \emph{guards}. A \emph{placement} with $q$ initial holes,
guards $Z$ and lengths $(X,Y)$ gives the root position zero, the other
vertices on its side distinct positions in $[q+1,q+X)$, and the
vertices on the other side distinct positions in $[0,Y)$, such that the
edge sums are distinct and not in $Z$. A \emph{plain profile} is a pair
of nondecreasing integer functions $X(k),Y(k)$, with $X(0)\ge1$, such
that there is a placement with lengths $(X(k),Y(k))$ for all $q\ge0$
and all $Z$ with $|Z|=k$. Its \emph{bases} are $X(0),Y(0)$, and its
\emph{cost} on a tree with $N$ vertices is $f=X(0)+Y(0)-N$. With
$q=k=0$ a profile of $T$ gives $F\le f$.

It is useful to give the second side some extra room which depends on the
forbidden sums, and to pay for this room only once, after the last join.
An \emph{allowance} is a nondecreasing function $h$ on the
nonnegative integers with $h(0)=0$. We use only
\[
     h_*(b)=b-\one_{b>0}\qquad\text{and}\qquad h_1(b)=b .
\]
A \emph{raw profile} $(X,Y;h)$ is defined like a plain profile, but
with second positions in $[0,Y(k)+h(b))$, where $b$ is the least
solution of $b=|Z\cap[0,Y(k)+h(b))|$. It exists by monotone
iteration from zero. A plain profile is a raw profile for every
allowance, and a raw profile $(X,Y;h)$ gives the plain profile
$(X(k),Y(k)+h(k))$.

\begin{lemma}\label{join}
Let $(X,Y;h)$ be a raw profile of a rooted tree, with $h=h_*$ or
$h=h_1$. Attach to its root by a new edge the root of a tree with
plain profile $(A,B)$, where $A(0)\ge2$. The new tree has the raw
profile $(U,V;h)$ with
\[
 U(k)=\max_{\substack{i+j=k+1\\ i\ge1,\,j\ge0}}\{X(i)+B(j)\},\qquad
 V(k)=\max_{\substack{i+j=k+1\\ i\ge1,\,j\ge0}}\{Y(i)+A(j)\}.
\]
\end{lemma}
\begin{proof}
We place the second tree beyond the first one, by a translation if there is
enough room and by a reflection otherwise.

For $0\le u\le b$ both allowances satisfy
\begin{equation}\label{h}
   b-u<\min\{2(h(b)-h(u))+2,\ h(b)-h(u)+2\},
\end{equation}
since $h(b)-h(u)\ge b-u-1$, with equality only if $u=0<b$, in which
case the right side is $\min\{2b,b+1\}>b$.

Fix $q$, $Z$ and $k=|Z|$, and let $b$ be the least solution for the base
$V(k)$. For $1\le i\le k+1$ put
\[
 W_i=q+X(i),\qquad T_i=Y(i)+h(u_i),\qquad u_i=|Z\cap[0,T_i)|,\qquad
 y_i=\min([T_i,\infty)\setminus Z),
\]
with $u_i$ again the least solution. All four are nondecreasing in $i$,
and $u_i\le b$. Take the least fixed point
$i=1+|Z\cap[0,W_i+y_i)|$ and $j=k+1-i$.

Suppose first that $y_i+A(j)\le V(k)+h(b)$. Place the first tree with
the $i$ guards $(Z\cap[0,W_i+y_i))\cup\{y_i\}$. These agree with $Z$
below $T_i$, so its second positions are below $T_i$, and its first
positions are below $W_i$. Place the second tree with no initial holes
and with the remaining $j$ members of $Z$, reduced by $W_i+y_i$, as
guards. Translate its root side by $y_i$ and its other side by $W_i$.
The positions on each side are disjoint. The new edge has sum $y_i$,
which is excluded in the first tree and below all sums of the
second tree. The first tree has all sums below $W_i+y_i$. The first
length is at most $q+U(k)$, and the second is as required.

Suppose now that $y_i+A(j)>V(k)+h(b)$, and put
$\delta=h(b)-h(u_i)\ge0$. As $V(k)\ge Y(i)+A(j)$, the whole
interval $[T_i,T_i+\delta+1)$ lies in $Z$. There is an integer
\[
     y\in[V(k)+h(u_i)-1,\ V(k)+h(b))\setminus Z .
\]
Otherwise two intervals of length $\delta+1$ whose starting
points differ by $V(k)-Y(i)-1\ge1$ would lie in
$Z\cap[T_i,V(k)+h(b))$, and this set would have at least
$\min\{2\delta+2,\delta+2\}$ members. It has exactly $b-u_i$ members,
contradicting~\eqref{h}.

Iterate the nondecreasing map $t\mapsto|(Z\cup\{y\})\cap[0,W_t+T_t)|$
downwards from $i$ to a fixed point $i'\le i$. Its value at $i$ is at
most $i$, since $T_i\le y_i$. Its value at $1$ is at least one:
otherwise $Z$ has no member below $W_1+T_1$, so that $y_1=T_1$ and
$i=1$, and the first case would have applied, as
$T_1+A(k)\le V(k)+h(b)$. So $i'\ge1$. Put $j'=k+1-i'$, $W=W_{i'}$ and
$T'=T_{i'}$. Then
\[
        y+1\ge V(k)+h(u_i)\ge T'+A(j').
\]
Place the first tree in lengths $W,T'$, with the $i'$ members of
$Z\cup\{y\}$ below $W+T'$ as guards. This is possible since
$y\ge T'$. Place the second tree with no
initial holes and with guards $W+B(j')-1+y-\zeta$, where $\zeta$ runs
over the other $j'$ members of $Z\cup\{y\}$, omitting negative values.
Then send its root side position $\alpha$ to $y-\alpha$ and its other
position $\beta$ to $W+B(j')-1-\beta$. The images lie in $[T',y+1)$ and
$[W,W+B(j'))$. The sums are at least $W+T'$ and avoid the
guards, so they also avoid $y$, which is the sum on the new edge.
The length bounds follow from $y<V(k)+h(b)$ and $W+B(j')\le q+U(k)$.
\end{proof}

The proof used the first tree only with at least one guard. This
gives the following.

\begin{lemma}\label{positive}
In Lemma~\ref{join} it suffices that the raw profile $(X,Y;h)$ exists
for $k\ge1$.\qed
\end{lemma}

If all profiles are linear, with $X(k)=X+ck$, $Y(k)=Y+dk$, $A(k)=A+c'k$
and $B(k)=B+d'k$, then Lemma~\ref{join} gives
\begin{equation}\label{linear}
  U(k)=X+c+B+\max(c,d')k,\qquad V(k)=Y+d+A+\max(d,c')k .
\end{equation}
So a join costs $c+d$ in addition to the costs of the two trees. The
allowance is paid only once, at the end.

There is a variant for the last join. Since $h(b)\le b$, the second
positions of a raw profile with second function $Y$ fit in the least
initial interval that contains $Y(k)$ nonguards. Let $y_i$ be the nonguard with exactly
$Y(i+1)$ nonguards below it and $W_i=q+X(i+1)$, and choose
$i=|Z\cap[0,W_i+y_i)|$. Place the first tree with the $i$ guards below
$W_i+y_i$ and the additional guard $y_i$, and translate the second tree
from $(y_i,W_i)$. As $y_i\le Y(i+1)+i$, this gives in the linear case
the plain profile with
\begin{equation}\label{available}
  \text{bases as in \eqref{linear} and slopes } \max(c,d'),\ \max(d+1,c').
\end{equation}

\paragraph{Two tests at zero guards.}
The next two lemmas reduce the second base of a list by one at
$k=0$. A rooted tree passes the \emph{marker test} at $(X,Y)$ if for
every $q$ it has a placement without guards in lengths
$(X+1,Y+1)$ such that some $y\in[0,Y]$ is neither a second position nor
an edge sum, and all edge sums are below $q+X+1+y$.

\begin{lemma}\label{last}
Let a tree have raw profile $(X+k,Y+k;h)$ for $k\ge1$, and attach at its
root a tree with plain profile of bases $(A',B')$. Suppose that the
second tree has, without guards and initial holes, a placement in
lengths $(A'-1,B')$, where $A'\ge2$. Then for $k=0$ and every $q$ the new tree has a
placement in lengths $(X+1+B',\,Y+A')$.
\end{lemma}
\begin{proof}
Place the first tree with the single guard $Y+1$. Its second length is
then $Y+1$, and its first positions are below $W=q+X+1$. Translate the
second tree from $(Y+1,W)$. The joining sum $Y+1$ was excluded, and the
sums of the second tree are at least $Y+1+W$, above all sums of the
first tree. The root side of the second tree ends below
$Y+1+A'-1=Y+A'$.
\end{proof}

\begin{lemma}\label{marker}
The conclusion of Lemma~\ref{last} also holds if the first tree passes
the marker test at $(X,Y)$ and the second tree is arbitrary.
\end{lemma}
\begin{proof}
Let $y$ be as in the marker test. Place the second tree with $Y-y$
initial holes and no guards, and translate it from $(y,q+X+1)$. Its
root is at $y$, its other positions on that side are in
$[Y+1,Y+A')$, the joining sum is $y$, and its other sums are at
least $q+X+1+y$.
\end{proof}

\section{Slopes and prices}\label{sec:prices}

If many trees are joined at one root, the total cost depends on their slopes
and on the order of the joins. In this section we give each pair of slopes a
price, and we show that the list can be ordered so that the prices of the
children pay for the joins and for the price of the result, up to a small
constant.

We use linear profiles in which each coordinate has an integer slope
$c\ge1$, meaning an increment $ck$, or a \emph{starred} slope $c^*$,
meaning the increment $ck-\one_{k>0}$. For a pair of slopes $(c,d)$, with
stars ignored in comparisons, the \emph{rank} is $r=\max(c,d)$. We allow a
star only on a coordinate equal to the rank and only if $r\ge2$. We allow
two stars only in the pair $W=(2^*,2^*)$. A star can always be dropped. A
tree with slopes $(1,1)$ is a \emph{unit}. The \emph{price} of a nonunit
pair is $p=12r+\gamma$, where
\begin{equation}\label{price}
\begin{array}{c|rr}
 \gamma &\text{no star}&\text{one star}\\\hline
 c>d&0&-2\\
 c<d&-2&-4\\
 c=d&3&1
\end{array}
\qquad\text{and}\qquad p(W)=24 .
\end{equation}
For example $(1,2^*)$, $(1,2)$, $(2^*,2)$ and $(2,2)$ have prices
$20,22,25,27$. Every nonunit has price at least $20$.

Consider a root with a list of children, each carrying a tree with a
linear profile. Suppose that some initial construction uses the first
child and yields a plain profile with the slopes of this child
interchanged and all its stars retained. Join the other children by
Lemma~\ref{join} with $h=h_*$. Let $U_j$ and $V_j$ be the maxima of the
first and of the second slopes of the first $j$ children, and let
$U_0=V_0=0$. Let $e_j$ be the number of starred coordinates of child $j$
which set a strict new maximum in their coordinate.

\begin{lemma}\label{listcost}
For a list of $s\ge2$ children, each with first base at least two, the
cost beyond the initial construction and the costs of the children is
\[
               \Lambda=\sum_{j<s}(U_j+V_j-e_j),
\]
and the resulting tree has slopes $(V_s,\max(U_{s-1}+1,c_s))$, where
$c_s$ is the first slope of the last child. If $c_s\le U_{s-1}$, the second
slope has a star. The first slope has a star if the last child has a
starred second slope $d_s>V_{s-1}$.
\end{lemma}
\begin{proof}
In one coordinate, let an initial segment of the list have increment
function $ak$ for $k\ge1$, after a star has been used at $k=1$, and let the
next child contribute slope $b$ with star $\epsilon\in\{0,1\}$. By
Lemma~\ref{join} the new increment function is
$\max(ak,bk-\epsilon\one_{k>0})$, measured from the new base. So the raw
profile has a star exactly if the child just joined has set a strict new
maximum with it, and then the star lowers the cost of the next join by one. This gives the formula for
$\Lambda$. If $c_s\le U_{s-1}$, join the last child by
Lemma~\ref{join} and pay the allowance $h_*(k)$, which gives second slope
$U_{s-1}+1$ with a star. Otherwise use~\eqref{available}. The first
coordinate is the same in both cases. For $s=2$ the initial construction
takes the place of the first join, with the same conclusion.
\end{proof}

\begin{lemma}\label{prices}
A list of nonunits can be ordered so that
\begin{equation}\label{priceineq}
                  6\Lambda+p_{\rm out}\le 2+\sum_j p_j .
\end{equation}
The same holds for the part of a list after initial units, if for each
of these units two extra units of cost are charged, including the step
from the units to the first nonunit, with one exception. If there is just
one nonunit after the units, the right side of~\eqref{priceineq} has to be
raised by one if this nonunit is $(1,2)$ and by two if it is $(1,2^*)$.
\end{lemma}
\begin{proof}
A single child without units before it has its slopes interchanged. This
raises the price by at most two. Let $s\ge2$. For an initial segment of
the list call
\[
         \sum_j\bigl(p_j-6(U_j+V_j-e_j)\bigr)
\]
its credit. Order the children by increasing rank. We specify the order
within one rank $\rho$. Call a pair horizontal if $c>d$, vertical if $c<d$
and symmetric if $c=d$.

\paragraph{Credits of initial segments, without $W$.}
Let a rank contain $H$ horizontal and $K$ vertical pairs, of which $M$ have
no star. If both kinds occur, put all horizontals first and then all
verticals, or the other way round, and in the first group put a starred
pair first if there is one. Each pair of the first group contributes at
least six more than its $\gamma$, because one of the two maxima is below
$\rho$ at that time, and its first pair can also use its star. For the
second group count only $\gamma$. The two orders give credits at least
\[
\begin{aligned}
 &4(H-K)+2M+6\cdot\one_{\{\text{a starred horizontal occurs}\}},\\
 &2(K-H)+2M+6\cdot\one_{\{\text{a starred vertical occurs}\}}.
\end{aligned}
\]
If $H>K$ the first is at least six, since $M\ge H\ge2$ if no horizontal
has a star. If $K>H$ the second is at least six in the same way. If $H=K$,
one of them is at least six, except that for $H=K=1$ without stars both
are four. A group of horizontals alone has credit at least six, and a group
of verticals alone at least four. Put symmetric pairs after these. They
contribute at least their $\gamma>0$. A group with only symmetric pairs
gives at least three, and at least seven if a starred one comes
first. So every nonempty initial segment can be ordered to have credit
at least three, at least six if its first maximum is the larger one, and
at least four if its second maximum is the larger one.

\paragraph{The last child, without $W$.}
Write $U=U_s$, $V=V_s$ and $r=\max(U,V)$. We need that the credit of the
first $s-1$ children, together with $p_s+2$, is at least $p_{\rm out}$.

Let $U>V$. If the first maximum occurs only once, put its pair last. The
output is vertical of rank $r$ and $\gamma_s\ge-2$, which suffices. If it
occurs more than once, the output is $(V,(r+1)^*)$, of price
$12r+8$, so we need that the credit plus $\gamma_s$ is at least six.
If a top pair without star exists, put it last; the credit before it
is at least six. Otherwise all top pairs are starred horizontals, at least
one of them is in the initial segment, and its group contributes at least
ten, which also pays for $\gamma_s=-2$.

Let $V>U$. Put any top pair last. The output has rank $r$, and if it is
symmetric it has a star, since then $U_{s-1}=r-1$. So its
$\gamma$ is at most one, and $3-4+2=1$ suffices.

Let $U=V=r$. If the first maximum occurs only once, put its pair last. The
output has rank $r$ and $\gamma\le3$, and $3-2+2=3$ suffices. Otherwise
the output has price $12r+8$, and again the credit plus $\gamma_s$ must be
at least six. If all top pairs are horizontal or vertical, use
the better one of the two orders above. There are at least two
horizontals, and those bounds counted only $\gamma$ for the pairs in the
second group, so they include the last pair. If there is a
symmetric top pair without star, put it last and use $3+3=6$. There remains
the case that symmetric top pairs occur and all are starred. Put one
last, with $\gamma_s=1$. If another one remains, the top rank contributes at least five before
the last pair, by the bound four for the others if they exist and by the
bound seven if they do not. Otherwise there is a
horizontal, and the others at top rank contribute at least six before the last pair,
unless it has one horizontal and one vertical, both without star. In that
case put first the one whose maximum is in the coordinate where the
symmetric pair has no star, then the symmetric pair, and then the other
one. The credit plus the final $\gamma$ is at least $4+7-2\ge6$.

\paragraph{Lists containing $W$.}
A pair $W$ which is not last can use a star for each coordinate in which it
sets a strict new maximum. So its contribution is six times the number of
these coordinates. In rank two put horizontals and verticals first, in the
order above, then the symmetric pairs, with $W$ first if there are only
symmetric pairs, where it contributes twelve. All lower bounds for
credits stated above remain valid. If the final rank is larger than two,
the argument above applies without change.
Let the rank be two. If the first maximum occurs only once, put $W$ last.
The output has price at most $27$, and $24+2$ and the credit suffice. If it
occurs more than once, the output has price $32$, and we need credit
at least six before a last pair $W$, or the sum six as above. If there
is a symmetric pair without star, put it last. Otherwise, if there are only
symmetric pairs, start with $W$. If there are horizontals and no verticals,
end with $W$; the horizontals give six. If there are verticals and no
horizontals, there are at least two symmetric pairs. Put $W$ directly after
the verticals, where it contributes six, and end with a symmetric pair.
If both occur, use the better order and end with
$W$, except if there is one of each and both have no star. Then take
the horizontal, $W$, the other symmetric pairs, and the vertical, which
gives at least $6+6-2$.

\paragraph{Units first.}
After units the maxima are $1,1$, and each join after a unit costs two. A
star of a nonunit is on a slope at least two, so the conditions for new
maxima are unchanged at the first nonunit. With at least two nonunits the
computation is the same as before. With a single nonunit $(c,d)$ the output
is $(d,\max(2,c))$. If $c=1$ the second slope has a star, and a star on $d$
survives. For $d=2$ this gives $(2,2^*)$ of price $25$ from
$(1,2)$ and $W$ of price $24$ from $(1,2^*)$, which are increases of three
and four. For $d>2$ the increase is at most two. If $c>1$
use~\eqref{available}, keeping a star on $d$ if $d\ge c$. For a horizontal
input the output is vertical and the star may be dropped. For a symmetric
input with a star only on $c$ dropping it costs two. The pair $W$ keeps one
star. In all these cases the increase is at most two.
\end{proof}

\paragraph{The larger allowance.}
We shall sometimes replace $h_*$ by $h_1$ from some join of a
unit onwards. This only enlarges the raw profile. All computations for
initial segments remain valid and only the final price can change. If
the last first slope is a strict new maximum, \eqref{available}
applies as before. Otherwise only the star on the second slope is lost,
which costs at most two. In place of $W$ we take $(2^*,2)$, of price $25$.
For a list of at least two units the output is $(1,2)$, of price $22$,
instead of $(1,2^*)$, of price $20$.

\section{Units and the local structure}\label{sec:local}

This section contains the statements about small trees and about the
structure near one vertex on which the induction is based. Except for
Lemma~\ref{offset}, which we prove here, their proofs are contained in the
formalization and are described in Section~\ref{sec:lean}.

\paragraph{Small units.}
We use the following rooted trees. The tree $\PP$ is a path with four
vertices rooted at an end. The root of $\KK$ has one child, this child has
two children, and each of them has one leaf. The class $\CC$ consists of
five trees: $\KK_t$, $\KK_T$ and $\KK_e$ are obtained from $\KK$ by adding a
leaf at the root, at its child, or at one of the two vertices of height
one; $\mathcal D$ is a new root with $\KK$ attached as its only child; and
$\mathcal B$ has a root with two children, one of which has two leaf
children, while the other is followed by a path with two more vertices. Each
of these trees has two marks. Table~\ref{tab:units} lists bases of
profiles.

\begin{table}[ht]
\centering
\begin{tabular}{c|c|cccc|r}
 & vertices & ordinary & I & II & compact & $\delta$\\\hline
$\PP$           &4&$(2,2)$&$(2,2)$&$(2,2)$&--&$0$\\
$\KK$           &6&$(4,3)$&$(4,3)$&$(3,4)$&$(3,3)$&$-2$\\
$\KK_t$         &7&$(4,4)$&$(4,4)$&$(3,5)$&$(3,4)$&$0$\\
$\KK_T$         &7&$(5,3)$&$(5,3)$&$(4,4)$&$(4,3)$&$0$\\
$\KK_e$         &7&$(4,4)$&$(4,4)$&$(3,5)$&$(3,4)$&$0$\\
$\mathcal B$    &7&$(4,4)$&$(5,3)$&$(4,4)$&$(4,3)$&$0$\\
$\mathcal D$    &7&$(4,4)$&$(5,3)$&$(4,4)$&$(4,3)$&$0$
\end{tabular}
\caption{Bases of the small units. The number $\delta$ is the credit
defined in Section~\ref{sec:accounting}.}
\label{tab:units}
\end{table}

\begin{proposition}\label{units}
The following statements hold.
\begin{enumerate}
\item The bases in the first three columns of Table~\ref{tab:units} are
bases of plain profiles with slopes $(1,1)$. The compact bases give
placements with lengths increasing by $1$ per guard whenever $q\ge1$.
\item If $\KK$ has its root at position one instead of zero, then for
every set of $k$ guards it has a placement with all positions on both sides
in $[0,3+k)$.
\item Let the root of a tree have raw profile $(X+k,Y+k;h)$ for $k\ge1$,
with $h=h_*$ and $X\ge2$. Attach two trees to this root, and let
$X'=X+2+B_1+B_2$ and $Y'=Y+2+A_1+A_2$, where $(A_i,B_i)$ are their bases.
If the trees are $\PP$ and a member of $\CC$, or two members of $\CC$, with
bases from column \textup{I}, then for $k=0$ lengths
$(X',Y'-1)$ suffice for every $q$. If they are $\KK$ and a member of $\CC$,
with bases from column \textup{II}, then lengths $(X'-2,Y')$ suffice for
$k=0$ and $(X',Y'+1)$ for $k=1$.
\item Let a root have $t$ leaf children, and one more child whose branch is
$\KK$ or a member of $\CC$, with compact bases $(A,B)$. This tree has the raw
profile $(1+B+k,t+A+k;h_*)$ for $k\ge1$.
\end{enumerate}
\end{proposition}

The second part gives a saving at joins. We say that $\KK$ is
attached \emph{with offset}.

\begin{lemma}\label{offset}
Let a tree have raw profile $(X+k,Y+k;h)$ for $k\ge1$, with
$h\in\{h_*,h_1\}$ and $X\ge1$. Attaching $\KK$ to its
root gives the raw profile $(X+4+k,Y+4+k;h_1)$. This is one less in
cost than in Lemma~\ref{join}.
\end{lemma}
\begin{proof}
Let $q,Z,k$ be given. For $0\le i\le k$ put $W_i=q+X+i+1$ and let $y_i$ be
the nonguard with exactly $Y+i+2$ nonguards below it. Choose
$i=|Z\cap[0,W_i+y_i-1)|$ by monotone iteration and write $w=W_i$, $y=y_i$.
At least $Y+i+1$ nonguards are below $y-1$. So the first tree can be placed with the $i$ low guards and
the additional guard $y$, with first positions below $w$ and second
positions below $y-1$. Take the placement of $\KK$ from
Proposition~\ref{units}(2) for the other $k-i$ guards, reduced by
$w+y-1$, and translate it from $(y-1,w)$. Its root is at $y$, so the new
edge has sum $y$. The edge sums inside $\KK$ are at least $w+y-1>y$ and
avoid the guards, and all sums of the first tree are below $w+y-1$.
The first length is at most $q+X+4+k$. The second is at most
$y+2+k-i$, and at most $Y+i+2+1+(k-i)=Y+3+k$ nonguards lie strictly below
$y+1+k-i$. So it fits in the least interval with $Y+4+k$ nonguards.
\end{proof}

\paragraph{The structure at a vertex.}
Let $J$ be the set of vertices of height at least three. A child in $J$ of
a vertex $u\in J$ is called a \emph{member} at $u$. The \emph{short tree}
at $u$ consists of $u$ and the branches at all children of $u$ outside
$J$. Let $n_0$ be its number of vertices, $t$ the number of leaf children of
$u$, and $s$ the number of children of height two. Each child of height
two is marked by the first rule. Let $\eta\in\{0,1\}$, where $\eta=1$ is
allowed only if $u$ is marked. For integers $a,b$ put
\begin{equation}\label{score}
         C=a+b-n_0,\qquad d=2n_0+2(s+\eta)-6C .
\end{equation}
We call $d$ the \emph{score} of $(a,b)$. It is always even. We say that
$(a,b)$ is
\begin{itemize}
\item an \emph{ordinary charge} if for every member $x$ and every plain
profile of the branch at $x$, with bases $(A_1,B_1)$ and slopes $(c,d')$,
the short tree together with the branch at $x$ has a plain profile with
bases $(a+B_1,b+A_1)$ and slopes $(d',c)$, all stars retained;
\item a \emph{forced charge} if this holds even when the profile of the
branch at $x$ is available only for $q\ge1$;
\item a \emph{virtual member} if the short tree alone has the raw profile
$(a-1+k,b-1+k;h_*)$ for $k\ge1$.
\end{itemize}
So an ordinary or forced charge adds $C$ to the cost of the first member. A
virtual member is a unit of cost $C-2$, which may be used as the first
element of a list before the actual members. By Lemmas~\ref{positive}
and~\ref{offset} it is enough that it has a profile for $k\ge1$.

\begin{theorem}\label{local}
Let $u\in J$ have at least one member. Then at least one of the following
holds for suitable $(a,b)$ and $\eta$.
\begin{itemize}
\item[$\OO$] There is an ordinary charge with $d\ge8$, or a virtual member
with $d\ge8$ and $a\ge2$, $b\ge1$.
\item[$\RR$] There is a forced charge with $d\in\{2,4,6\}$.
\item[$\FF$] There is a forced charge with $d\in\{2,4,6\}$, as in $\RR$, but with
the short tree in a different list.
\item[$\GG$] There is an ordinary charge with $d\in\{4,6\}$.
\item[$\VV$] There is a virtual member with $d\in\{4,6\}$ and $a\ge3$, $b\ge1$.
\item[$\JJ$] All children of $u$ outside $J$ are leaves, $(a,b)=(1,t)$ is an
ordinary charge, and $d=2+2t\in\{2,4,6\}$.
\end{itemize}
Moreover, in each group the placements of Proposition~\ref{placements}
exist.
\end{theorem}

The short trees in $\RR$ and those in $\FF$ are given by two explicit lists,
which are contained in the formalization. Below we use only that
Proposition~\ref{placements} holds for them. To state this proposition we
need some notation. Let $w$ be a set of members at $u$ whose
branches $x_i$ are units with bases $(A_i,B_i)$. The \emph{reference lengths}
of $w$ for the pair $(a,b)$ are
\begin{equation}\label{ref}
     X=a-1+\sum_i(1+B_i),\qquad Y=b-1+\sum_i(1+A_i) .
\end{equation}
These are the bases that result from ordinary joins. Consider the short
tree together with the branches in $w$. We say that it has
\[
\begin{array}{c|l}
\tY & \text{if lengths }(X,Y-1)\text{ suffice for }k=0,\\
\tXY& \text{if lengths }(X-1,Y-1)\text{ suffice for }k=0\text{ and }(X,Y+1)\text{ for }k=1,\\
\tXX& \text{if lengths }(X-2,Y)\text{ suffice for }k=0\text{ and }(X,Y+1)\text{ for }k=1,\\
\tM & \text{if it passes the marker test at }(X,Y),
\end{array}
\]
in each case for every $q\ge0$. Finally, let $\EE$ be the set of the $26$ units in
Table~\ref{tab:E}, with the bases given there.

\begin{table}[ht]
\centering\small
\begin{tabular}{ll@{\qquad}ll@{\qquad}ll}
\toprule
parents & bases & parents & bases & parents & bases\\
\midrule
\texttt{0023}&$(2,3)$ & \texttt{0111416}&$(5,4)$ & \texttt{0123}&$(3,2)$\\
\texttt{0113}&$(3,2)$ & \texttt{0023255}&$(3,6)$ & \texttt{0113345}&$(5,4)$\\
\texttt{0122}&$(2,3)$ & \texttt{0113155}&$(4,5)$ & \texttt{0122245}&$(4,5)$\\
\texttt{0022056}&$(5,4)$ & \texttt{0121444}&$(3,6)$ & \texttt{0122344}&$(5,4)$\\
\texttt{0111056}&$(6,3)$ & \texttt{0122155}&$(3,6)$ & \texttt{0112236}&$(5,4)$\\
\texttt{0103355}&$(5,4)$ & \texttt{012045}&$(4,4)$ & \texttt{0123345}&$(5,4)$\\
\texttt{0103056}&$(5,4)$ & \texttt{0121416}&$(4,5)$ & \texttt{0023345}&$(4,5)$\\
\texttt{0003436}&$(3,6)$ & \texttt{0121416188}&$(5,8)$ & \texttt{01214067789}&$(6,9)$\\
\texttt{0022426}&$(4,5)$ & \texttt{0121416181a1c}&$(7,10)$ & &\\
\bottomrule
\end{tabular}
\caption{The set $\EE$. The vertices are numbered $0,1,2,\ldots$ from the root, and the word lists the parents of the vertices $1,2,\ldots$ in this order, where \texttt a stands for $10$ and \texttt c for $12$.}\label{tab:E}
\end{table}

\begin{proposition}\label{placements}
In the situation of Theorem~\ref{local} the following holds. In each part
the pair $(a,b)$ may be chosen depending on the part and on the tree, with
the same score $d$ and the same kind of charge. The branches $\PP$, $\KK$ and
those in $\CC$ have their ordinary bases from Table~\ref{tab:units} unless
stated otherwise.
\begin{enumerate}
\item\label{p:pathF} In $\FF$ at $d=2$, the short tree and one member $\PP$ form a
unit with bases $(a+1,b+2)$.
\item\label{p:redR} In $\RR$ at $d=2$, if the only member is $\PP$, then lengths
$(a+1,b+2)$ suffice for $k=0$ and every $q$.
\item\label{p:xyR} In $\RR$ at $d=2$, if all members are $\PP$ and there are at
least two, then they have $\tXY$.
\item\label{p:kpR} In $\RR$ at $d=2$, if one member is $\KK$ and the others, at
least one, are $\PP$, then they have $\tY$, where $\KK$ is counted with
its compact bases.
\item\label{p:m} In $\RR$ at $d=2$, and in every group $\RR,\FF,\GG,\VV,\JJ$ at
$d=4$, every nonempty set of members $\PP$ has $\tM$.
\item\label{p:yP} In every group at $d\in\{4,6\}$, if all members are $\PP$ and
there are at least two, then they have $\tY$.
\item\label{p:y} In $\VV$ with exactly one member, and in $\GG$ with
exactly two members, if all members are in $\{\PP\}\cup\CC$, then they have $\tY$.
\item\label{p:m4} At $d=4$, $\tM$ holds in $\VV$ for the empty set, in $\GG$ for
one member $\KK$, and in $\GG$ and $\VV$ for one member of $\CC$.
\item\label{p:xx} Let all members have their bases from column \textup{II}.
At $d=4$, $\tXX$ holds in $\GG$ and $\VV$ if one member is
$\KK$ and all others are $\PP$, where at least one other is required in
$\GG$. At $d=4$ it holds in $\GG$ if there are exactly two members, $\KK$ and
a member of $\CC$. In $\GG$ with exactly two members $\KK,\KK$,
at $d\in\{4,6\}$, it holds with $(X,Y)$ replaced by $(a+8,b+7)$.
\item\label{p:two} At $d=2$, $\tY$ holds in $\RR$ if two members are in $\EE$
and all others are $\PP$. It holds in $\FF$ and $\JJ$ if there are exactly
two members and both are in $\EE$.
\item\label{p:g4} In $\GG$ at $d=4$, if the only member is $\KK$, then
the branch at $u$ is in $\EE$, with bases $(6,9)$.
\end{enumerate}
\end{proposition}

\begin{proposition}\label{terminal}
Let $u\in J$ have no member, and let $N$ and $\mu'$ be the numbers of
vertices and of marked vertices of the branch at $u$. Put $Q=2N+2\mu'$. Then
one of the following holds.
\begin{enumerate}
\item The branch is a unit of cost $f$ with $6f+12+\delta\le Q$ for an
even $\delta\ge2$. If $\delta=2$, then the branch with these bases is in
$\EE$, or for $k=0$ and every $q$ its first length can be reduced by one.
\item The branch is $\PP$, $\KK$, or a member of $\CC$.
\item The branch has a plain profile with slopes $(2^*,2^*)$ and cost $f$ with
$6f+24\le Q$.
\end{enumerate}
\end{proposition}

\section{Accounting for a list}\label{sec:accounting}

We now add up the costs at one vertex and compare them with the numbers of
vertices and marks in its branch.

For a branch with $N$ vertices and $\mu'$ marks let $Q=2N+2\mu'$. Call a
nonunit profile of the branch \emph{paid} if its cost $f$ and price $p$
satisfy $6f+p\le Q$. A unit of cost $f$ has \emph{credit} $\delta$ if
$6f+12+\delta\le Q$. Table~\ref{tab:units} gives the credits of $\PP$, $\KK$
and the members of $\CC$, for all bases in its first three columns. We write $\UU$
for a unit with an even credit of at least two, such that, if only credit
two is guaranteed, it is in $\EE$ with the given bases or
its first length can be reduced by one at $k=0$ for every $q$.

At $u\in J$ with members $x_1,x_2,\ldots$ the value of $Q$ is at least
$2n_0+2(s+\eta)+\sum_iQ_i$, since all marks in the branches at the members
and all marks at children of height two are counted separately. Suppose
that each member has a paid nonunit or a unit with a credit. We always put all
units before all nonunits. A virtual member is the first unit, and by
\eqref{score} it has credit $d$, as $6(C-2)+12+d=2n_0+2(s+\eta)$. Let
\[
 \Ds=d+\sum(\text{credits of the units at members})
      +6\cdot(\text{units of cost saved}),
\]
where $d$ is counted once, also with a virtual member, and where the
savings are those described below.

\begin{lemma}\label{calc}
The branch at $u$ has the following profiles.
\begin{enumerate}
\item If no unit occurs and $d\ge2$, a paid nonunit. If the list
has a single element and this is a unit, a unit with credit $\Ds$.
\item If units and nonunits occur, a paid nonunit if $\Ds\ge4$. It suffices
that $\Ds\ge2$ unless there is just one nonunit and it is $(1,2^*)$ or $(1,2)$.
\item If the list has at least two elements, all units, a paid
nonunit with slopes $(1,2^*)$ if $\Ds\ge8$.
\end{enumerate}
If the larger allowance $h_1$ is used, the bounds for $\Ds$ in
\textup{(2)} and \textup{(3)} increase by two, and the slopes in
\textup{(3)} are $(1,2)$.
\end{lemma}
\begin{proof}
By~\eqref{score}, $6C=2n_0+2(s+\eta)-d$. Without units the cost is
$C+\sum f_i+\Lambda$, and Lemma~\ref{prices} gives
\[
 6f+p_{\rm out}\le 6C+\sum_i(6f_i+p_i)+2\le Q-d+2 .
\]
A single unit $x_1$ gives cost $C+f_1$ and credit $d+\delta_1$. With $r$
units before nonunits, each unit contributes $6f_i\le Q_i-12-\delta_i$,
and its two extra units of cost contribute $12$. So
$6f+p_{\rm out}\le Q-\Ds+2$, where $2$ has to be replaced by at most $4$ in
the exceptional case. If there are $r\ge2$ units and nothing else, the
joins cost $2(r-1)$, so $6f\le Q-\Ds-12$, and the output $(1,2^*)$
has price $20$. A virtual member is counted as a unit with its own
cost and no initial charge. The last claim follows from the remarks on the
larger allowance.
\end{proof}

\paragraph{Savings.}
We use the following savings of one unit of cost, each of which adds six to
$\Ds$.
\begin{itemize}
\item[(a)] If there is a forced charge and the first member is $\KK$ or in
$\CC$, use its compact bases. In $\JJ$ this is also possible if the list has
at least two members, by Proposition~\ref{units}(4), because a raw profile
for $k\ge1$ is enough if another join follows.
\item[(b)] Each $\KK$ which is not the first unit is attached with
offset, by Lemma~\ref{offset}. Its net contribution to $\Ds$ is
$-2+6=4$. From this step on the larger allowance is used, and its effect on
the bounds in Lemma~\ref{calc} is counted only once.
\item[(c)] In $\FF$ at $d=2$, a first member $\PP$ saves one by
Proposition~\ref{placements}(\ref{p:pathF}). In $\JJ$ at $d=2$, where the
short tree is a single vertex, the same holds if the list has at least two
members.
\end{itemize}
For (c) in $\JJ$ we use the following fact. The path with five vertices
rooted at an end has, for every $q$ and every $Z$ with $k\ge1$ members except
$q=0,\ Z=\{2\}$, a placement with first positions in $[q+1,q+k+2]$ and
second positions in $[0,k]$. This is proved by a short case distinction. In
the exceptional case the next join can be done with guard $\{1\}$
instead and the positions $0,2,2,1$ after the root, where the next member
starts at $(1,4)$ with one initial hole. These steps are contained in the
formalization.

\paragraph{Final reductions.}
Let the list consist of at least two units and let $X,Y$ be the bases of the
result, so that the slopes are $(1,2^*)$, or $(1,2)$ with the larger
allowance. These agree with the reference lengths~\eqref{ref}, where for a
$\KK$ attached with offset both $1+A_i$ and $1+B_i$ are replaced by four.
The following table shows how the output can be replaced if one of the
tests holds, and the resulting gain in $6f+p$.
\begin{equation}\label{gain}
\begin{array}{cc|c|c|c}
 \text{old slopes}&\text{test}&\text{new bases}&
             \text{new slopes}&\text{gain}\\\hline
 (1,2^*)&\tY&(X,Y-1)&(1,2)&4\\
 (1,2^*)&\tXY&(X-1,Y-1)&(2^*,2)&7\\
 (1,2^*)&\tXX&(X-2,Y)&(2,2^*)&7\\
 (1,2)&\tXX&(X-2,Y)&(2,2)&7
\end{array}
\end{equation}
Indeed, in the first row the new lengths agree with the old ones for
$k\ge1$. In the other rows the tests give the new lengths for $k\le1$,
and for $k\ge2$ the new first length is at least $X+2k-2\ge X+k$, while the
second is not smaller than before. The old prices are $20$ and $22$, and the new
ones are $22,25,25,27$.

By Lemmas~\ref{last} and~\ref{marker}, $\tY$ holds if the first
length of the last unit can be reduced by one at $k=0$, or if the units before
it have $\tM$. The second argument also applies if the last element is a single
nonunit with slopes $(1,2^*)$ or $(1,2)$ after units, with the allowance
$h_*$. By Lemma~\ref{prices} the output then has slopes $(2^*,2^*)$ or $(2,2^*)$,
and reducing its second base by one gives $(2^*,2)$ or $(2,2)$,
a gain of five or four. So in this case $\Ds\ge2$ suffices in
Lemma~\ref{calc}(2) if the units before the nonunit have $\tM$.

Finally, let the last two units be $\PP,\CC$ or $\CC,\CC$ (here $\CC$
stands for any member of the class) after at least one other unit, all joined
with allowance $h_*$. By
Proposition~\ref{units}(3) the result has $\tY$ with bases from column I. If
they are $\KK,\CC$, it has $\tXX$ with bases from column II. The first base
of the part before them is at least two, since it contains a vertex at
distance two from its root, or by the condition on $a$ for a virtual member.

\section{The induction}\label{sec:induction}

We can now treat all vertices in $J$ by induction, and then prove
Theorem~\ref{main}.

\begin{lemma}\label{ind}
For every $u\in J$ the branch at $u$ has a paid nonunit, or it is $\PP$, $\KK$ or
a member of $\CC$, or it is a unit $\UU$.
\end{lemma}
\begin{proof}
We use induction on the size of the branch. If $u$ has no member, this is
Proposition~\ref{terminal}. Let $u$ have a member, assume the
claim for all members, and use the group of $u$ in Theorem~\ref{local}. All
scores and credits are even. In each case we choose the order of the list and
the savings so that $\Ds$ is large enough for Lemma~\ref{calc}. Where this is
not enough, we use the final reductions of Section~\ref{sec:accounting}.

\paragraph{No units, or a single element.}
If no unit occurs, use Lemma~\ref{calc}(1). Let the list have a single
element, and let it be a unit. Then there is no virtual member. If the
member is $\UU$, the credit is at least $2+2$. In $\RR$ and $\FF$, a
member $\KK$ or in $\CC$ with saving (a) gives credit at least
$2-2+6$. A member $\PP$ gives credit $d\ge4$, or $d=2$. In $\FF$ at $d=2$ use
saving (c). In $\RR$ at $d=2$ the credit is two and the first
length can be reduced by one, by
Proposition~\ref{placements}(\ref{p:redR}). So the result is $\UU$ in all
these cases. In the other groups, the credit is at least four if $d\ge6$.
Let $d=4$. Only $\KK$ has to be considered. In $\JJ$ the branch at $u$ is a new root
with one leaf and $\KK$, with bases $(4,5)$. In $\GG$ use
Proposition~\ref{placements}(\ref{p:g4}). Both are in $\EE$ and have
credit two. Let $d=2$. Then the group is $\JJ$ and $t=0$. A new root over
$\KK$ is $\mathcal D\in\CC$. A new root over $\PP$ or a member of $\CC$ with
ordinary bases $(A_1,B_1)$ has bases $(1+B_1,A_1)$ and credit two, and these
six units are in $\EE$.

\paragraph{Group $\OO$.}
From now on the list has at least two elements, including a virtual
member if there is one, and at least one unit. Let $d\ge8$. Put a virtual
member first, and otherwise start with a unit other than $\KK$ if possible. Use
offsets for all further $\KK$. Without any $\KK$ we have $\Ds\ge8$. If some
$\KK$ has an offset, then $\Ds\ge8-2+4=10$. Otherwise there is a single
unit $\KK$ followed by nonunits, and $\Ds\ge6$. Lemma~\ref{calc} applies in
each case.

\paragraph{Groups $\RR,\FF,\JJ$, savings at the first member.}
If a member in $\CC$ occurs, put it first with saving (a), and use
offsets for all $\KK$. Then $\Ds\ge2+6=8$, and $\Ds\ge12$ if there is
an offset. If $d=2$ in $\FF$ or $\JJ$ and a $\PP$ occurs, put it
first with saving (c), with the same result. Assume that neither case applies.

If a $\KK$ occurs, put one first with saving (a) and use offsets for the
others. With an offset $\Ds\ge2+4+4=10$. Without an offset
$\Ds\ge6$, which suffices unless all members are units, $d=2$ and no
$\UU$ occurs. Then the other members are $\PP$, so the group is $\RR$, and
$\tY$ holds by Proposition~\ref{placements}(\ref{p:kpR}). Its gain of four
suffices.

\paragraph{Groups $\RR,\FF,\JJ$, the remaining lists.}
Now all units are $\PP$ or $\UU$. If nonunits occur, only $\Ds=2$ could be
too small. Then $d=2$ and all units are $\PP$, so the group is $\RR$, and
the units have $\tM$ by Proposition~\ref{placements}(\ref{p:m}). So $\Ds=2$ is
sufficient.

Let all members be units and $\Ds<8$. If there is no $\UU$, use $\tY$ for
$d\ge4$, by Proposition~\ref{placements}(\ref{p:yP}), and
$\tXY$ for $d=2$, by Proposition~\ref{placements}(\ref{p:xyR}), since the
group is then $\RR$. The gains give at least $4+4$ and $2+7$. If there is exactly
one $\UU$, then there is a $\PP$ and $d\le4$. Put $\UU$ last. The other
units have $\tM$ by Proposition~\ref{placements}(\ref{p:m}), where the group is
$\RR$ if $d=2$. Since $\Ds\ge4$, the gain of four suffices. If there are at least
two $\UU$, then $\Ds<8$ implies that $d=2$ and that there are exactly two, both
with credit two. If the first length of one of them can be reduced by one,
put it last. Otherwise both are in $\EE$, and
Proposition~\ref{placements}(\ref{p:two}) applies, because the group is
$\RR$ if there are also members $\PP$. In both cases $\tY$ holds, and
$\Ds+4\ge10$.

\paragraph{Groups $\GG,\VV$ with a member $\KK$.}
Put a virtual member first, and otherwise start with a unit other than $\KK$
if possible, and use offsets for all further $\KK$. Suppose that nonunits
occur. With an offset, $\Ds\ge4-2+4=6$, which suffices. Without an offset, $\KK$ is
the only unit and the group is $\GG$. Then $\Ds=d-2$, and for $d=4$ we use
$\tM$ from Proposition~\ref{placements}(\ref{p:m4}), so that $\Ds=2$ suffices.

Suppose that all members are units. If all are $\KK$ and the group is $\GG$,
there are at least two. Three or more give $\Ds\ge4-2+8=10$. For exactly two
take the first with bases $(3,4)$ and the second with offset. The bases are
$(a+8,b+7)$, the slopes are $(1,2)$, and $\Ds\ge6$. By
Proposition~\ref{placements}(\ref{p:xx}) $\tXX$ holds, and $\Ds+7\ge13$, where
$10$ is needed.

Otherwise some unit, possibly the virtual member, is different from
$\KK$ and comes first. With two or more $\KK$ we have $\Ds\ge4+8$. With one $\KK$ we
have $\Ds\ge10$ if $d=6$ or if some member is $\UU$. There remains the case
that $d=4$, exactly one member is $\KK$, and all other members are in
$\{\PP\}\cup\CC$. Here we use neither offsets nor compact bases, but bases from
column II. Then $\Ds=4-2=2$, where $8$ is needed. If a member in $\CC$
occurs, put $\KK$ and this member last. If other units come before them, possibly only
the virtual member, $\tXX$ holds by Proposition~\ref{units}(3). If not, the
group is $\GG$ with exactly these two members, and $\tXX$ holds by
Proposition~\ref{placements}(\ref{p:xx}). If no member is in $\CC$, the
same part gives $\tXX$. The gain of seven suffices.

\paragraph{Groups $\GG,\VV$ without $\KK$.}
If nonunits occur, $\Ds\ge4$ suffices. Let all members be units and $\Ds<8$. Then
at most one $\UU$ occurs, and $d=4$ if it occurs. We show that $\tY$ holds,
which gives $\Ds+4\ge8$.

If a member in $\CC$ and another member in $\{\PP\}\cup\CC$ occur, put
these two last. If other units come before them, use
Proposition~\ref{units}(3) with column I. If not, the group is $\GG$ with exactly
these two members, and Proposition~\ref{placements}(\ref{p:y}) applies. If all
members are $\PP$, use Proposition~\ref{placements}(\ref{p:yP}) if there are at
least two, and part~(\ref{p:y}) if there is only one, in which case the group is
$\VV$. Part~(\ref{p:y}) also applies if the only member is in $\CC$.

In the remaining case one member is $\UU$ and $d=4$. Put it last. Before
it there are one or more $\PP$, or one member of $\CC$, or only the
virtual member. In each case these have $\tM$, by
Proposition~\ref{placements}(\ref{p:m}) and~(\ref{p:m4}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For $m\le2$ the tree is a path and has a graceful labelling. Let $m\ge3$ and
root $T$ at a leaf. The bound $F\le a-1$ holds by Lemma~\ref{queue}. If $J$ is
empty, then $T$ is a star, and $F=0$ is obtained with label zero at its centre.
Otherwise the root is in $J$, and we apply Lemma~\ref{ind} to it. If $T$ is
$\PP$, $\KK$ or a member of $\CC$, then $m=3,5,6$ and $F\le0,1,1$ by
Table~\ref{tab:units}, and these numbers are equal to $\lfloor2m/5\rfloor-1$. In
the other cases $F\le f$, where $6f+p\le 2n+2\mu$ with $p\ge20$, or
$6f+12+\delta\le2n+2\mu$ with $\delta\ge2$. So
$6F\le2n+2\mu-14$. With $2F\le n-\mu$ from Lemma~\ref{queue} we get
\[
   10F\le(2n+2\mu-14)+2(n-\mu)=4n-14=4m-10 .
\]
Since $F$ is an integer, $F\le\lfloor2m/5\rfloor-1$.
\end{proof}

\section{The local results and the formal verification}\label{sec:lean}

Theorem~\ref{main} and all results used in its proof have been formalized
in Lean~4 with Mathlib. This includes Theorem~\ref{local} and
Propositions~\ref{units}, \ref{placements} and~\ref{terminal}, whose proofs
are not written out in this paper. Here we describe
these proofs and the formalization.

\paragraph{Parameters of a short tree.}
Let $h$ and $s$ be the numbers of children of $u$ of height one and two, and
$t$ the number of its leaf children. Call a grandchild of $u$ in the short
tree \emph{bare} if it is a leaf, and a \emph{centre} otherwise. Let $P$ be
the number of centres and $P+e$ the number of their children, which are all
leaves. Let $\ell$ be the number of children of $u$ which have both bare
children and centres as children, and let $h+\ell+\rho$ be the number of bare
grandchildren. A short tree then has
\[
        n_0=1+s+2(h+P)+e+\ell+\rho+t
\]
vertices, and the classification depends only on the tuple
$(h,s,P,e,\ell,\rho,t)$, except for the choice of $(a,b)$ in a few cases.

\paragraph{Constructions.}
All charges come from one scheme. The leaf children of $u$ and then its other
children get the first nonguards on the second side. The grandchildren get
positions on the first side, and then the remaining leaves get
positions on the second side above all guards passed so far. At each stage
one has to choose distinct positions with distinct sums from lists, where the
sums in one group are translates by a fixed number. The basic tool is the
following consequence of the Combinatorial Nullstellensatz~\cite{Alon}, also
used in~\cite{T3}. If $n'$ elements have lists of sizes at least
$n'+d_0,\ldots,n'+d_{n'-1}$, then distinct elements with distinct translates,
by arbitrary prescribed numbers, can be chosen from the lists if some
integers $z_j\le d_j$ with sum zero have the property that
$\prod_j x_{z_j}$ has a nonzero coefficient in
$\det(x_{j-i})_{0\le i,j<n'}$. In particular, this holds if all $d_j\ge0$. The
quality of a construction is measured by its saving over the trivial
estimate, and several constructions are used, which differ in the order of the
groups and in the vertices that share sums with the next stage.

\paragraph{The classification.}
General estimates for the savings show that the score in
Theorem~\ref{local} is at least eight, and the corresponding number for
branches without members at least four, outside a bounded region of
parameters. In that region we have $P\le39$, $h+P<3s+26$ and
$e+\ell+\rho\le s+7$, and the number $t$ only raises the score. The tuples in this
region are treated by computation. After this, $2953$ tuples with members remain with
a score in $\{2,4,6\}$, namely $2803$ in $\RR$, $89$ in $\FF$, $14$ in $\GG$,
$44$ in $\VV$ and $3$ in $\JJ$. For branches without members $174$ tuples
remain. They are those of $\PP$, $\KK$, the members of $\CC$ with no member at
their root, three tuples which lead to the slopes $(2^*,2^*)$ in
Proposition~\ref{terminal}, and $165$ tuples with credit two. The formalization
contains these lists as tables and proves that they are complete.

\paragraph{Placements.}
Proposition~\ref{placements} and the statement about credit two in
Proposition~\ref{terminal} concern all trees with a tuple from the tables, and
lists of members of any length. For given $q$ and given guards a placement is
an explicit list of positions. Large $q$ and large guards reduce to a bounded
range by translating all positions other than that of the root and
those of its children. The number of members $\PP$ is reduced
to a bounded range by a construction that places all of them
simultaneously. If the tree without them allows lengths $(a'+1,b'+1)$ for one
guard, with $a'\ge2$ and $b'\ge3$, then for all $r\ge b'+5$ the
tree with $r$ members $\PP$ added allows lengths $(a'+3r-2,b'+3r-1)$ for one
guard. For the remaining cases, certificates were found by search programs
and are checked in Lean. Many trees and values of $q$ are covered by a
single certificate, which consists of a pattern for the positions of the
children and grandchildren of the root together with a list condition for the
remaining leaves.

\paragraph{The formalization.}
The formalization uses Lean~4.33.1 and Mathlib, and consists of $5578$ files. About $400$
of them contain the definitions and the general arguments. The others
contain tables and certificates that were generated by programs. These
programs do not have to be trusted, because every certificate is checked by
the Lean kernel. The kernel evaluates a decision procedure whose correctness
is proved in Lean. The option \lean{native\_decide}, which would add the compiler to
the trusted base, is not used. The final theorem depends only on the
three standard axioms \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound}. In the formalization it reads as follows, where
\lean{\#A} is the number of elements of $A$ and \lean{edgeLen f} maps an edge
$uv$ to $|f(u)-f(v)|$.
\begin{quote}\small
\begin{verbatim}
theorem main (hT : G.IsTree) (A : Finset V)
    (hA : ∀ u v, G.Adj u v → (u ∈ A ↔ v ∉ A)) :
    ∃ f : V → ℕ, Function.Injective f ∧
      (∀ v, f v ≤ #G.edgeFinset + (if #G.edgeFinset ≤ 2 then 0
        else min (min #A #Aᶜ - 1) (2 * #G.edgeFinset / 5 - 1))) ∧
      Set.InjOn (edgeLen f) G.edgeSet
\end{verbatim}
\end{quote}
Table~\ref{tab:lean} relates our results to the formalization.
Corollary~\ref{cor} follows from \lean{main}.

\begin{table}[H]
\centering\footnotesize\renewcommand{\arraystretch}{0.95}
\begin{tabular}{lll}
\toprule
Result & Name in Lean & File\\
\midrule
Theorem~\ref{main} & \lean{main} & \lean{SevenFifths}\\
Lemma~\ref{queue} & \lean{queueBound}, \lean{halfSurplus} & \lean{SFQueue}, \lean{PairedSurplus}\\
Definitions in Sections~\ref{sec:profiles} and~\ref{sec:prices} & \lean{Prof}, \lean{ProfH}, \lean{Sl} & \lean{SFProfile}\\
Lemma~\ref{join} for units & \lean{chain\_unit} & \lean{SFInd}\\
Proposition~\ref{units}(1) & \lean{unit\_I}, \lean{unit\_II}, \lean{unit\_c} & \lean{SFInd}\\
Proposition~\ref{units}(2), Lemma~\ref{offset} & \lean{chain\_offK} & \lean{SFInd}\\
Proposition~\ref{units}(3) & \lean{pairB} & \lean{SFInd}\\
Proposition~\ref{units}(4) & \lean{chain\_Jcompact} & \lean{SFInd}\\
Path fact in Section~\ref{sec:accounting} & \lean{chain\_Jpath} & \lean{SFInd}\\
Theorem~\ref{local} & \lean{local\_menu} & \lean{SFInd}\\
Proposition~\ref{placements} & the theorems \lean{P\_...} & \lean{SFPlace}\\
Proposition~\ref{terminal} & \lean{terminal} & \lean{SFInd}\\
Lemma~\ref{ind} & \lean{indLemma} & \lean{SFInd}\\
$6F\le2n+2\mu-14$ & \lean{budgetBound} & \lean{SFBudget}\\
\bottomrule
\end{tabular}
\caption{Results and their formal counterparts.}\label{tab:lean}
\end{table}

\section*{Statement on the use of AI}\label{statement}
The proof in this paper was obtained mainly by an AI system, OpenAI's
GPT-6.3 Astra, working under the direction of the author. It was
reviewed by the author with the help of a second AI system,
Anthropic's Claude, which checked the main steps of the argument and
wrote the Lean formalization.

\end{document}